\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,graphicx,booktabs,array}
\usepackage{xcolor}
\definecolor{ink}{RGB}{91,29,52}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Dr Raj Kadiwar},pdftitle={Arbitrarily delayed arithmetic detection — rational symbols and cycle classes at prescribed coefficient levels},pdfsubject={Preprint. Version 1, 2 January 2027.}}

\newsavebox{\formulaBox}
\newlength{\formulaLimit}
\newcommand{\dispeq}[2]{%
  \par\addvspace{7pt}\begingroup\noindent
  \setlength{\formulaLimit}{\linewidth}%
  \if\relax\detokenize{#2}\relax\else\addtolength{\formulaLimit}{-4em}\fi
  \sbox{\formulaBox}{$\displaystyle #1$}%
  \ifdim\wd\formulaBox>\formulaLimit
    \typeout{FITTED \the\inputlineno: \the\wd\formulaBox, limit \the\formulaLimit}%
    \makebox[\linewidth][c]{\resizebox{\formulaLimit}{!}{\usebox{\formulaBox}}}%
  \else\makebox[\linewidth][c]{\usebox{\formulaBox}}\fi
  \llap{#2}\par\endgroup\addvspace{7pt}}
\newcommand{\CorrespondenceEmail}{raj@kadiwar.com}
\newcommand{\ResearcherORCID}{https://orcid.org/0009-0004-8999-0262}
\hypersetup{pdfinfo={AuthorGivenName={Raj},AuthorFamilyName={Kadiwar},AuthorAffiliation={Independent Researcher, London, United Kingdom},AuthorORCID={\ResearcherORCID},AuthorEmail={\CorrespondenceEmail},Version={1}}}
\definecolor{titleInk}{RGB}{14,52,81}
\definecolor{titleSea}{RGB}{0,90,88}
\begin{document}
\thispagestyle{plain}
\begin{center}
\vspace*{-24.31pt}
{\small\color{titleSea}\textsc{Preprint}\enspace $\cdot$\enspace Version 1\enspace $\cdot$\enspace 2 January 2027}\par
\vspace{6pt}
{\LARGE\bfseries\color{titleInk}Arbitrarily delayed arithmetic detection\par}
\vspace{4pt}
{\large\color{titleInk} Rational symbols and cycle classes at prescribed coefficient levels\par}
\vspace{12pt}
{\large\bfseries Dr Raj Kadiwar\par}
\end{center}
\begin{abstract}For each prime \(\ell\) and each \(h\ge1\), we construct four symbols of rational points on abelian varieties over \(\mathbf Q\). Their first detecting modulus is \(\ell^{h+1}\). We compute the corresponding arithmetic cycle classes at every level and exhibit a split subgroup of the full integral Chow group and a compatible summand of the finite coefficient maps. The local argument uses a tame inertia action and the elementary divisors of a Frobenius difference.\end{abstract}
\section*{1. Statement}

For each prime \(\ell\) and positive integer \(h\) there exist abelian varieties \(A,B/\mathbf Q\) and points

\dispeq{P_1,P_2\in A[\ell](\mathbf Q),\qquad
             Q_1,Q_2\in B[\ell](\mathbf Q)}{}

with the following properties.

\noindent\textbullet\enspace In the Somekawa group \(K(\mathbf Q;A,B)\) the four symbols \(\{P_i,Q_j\}\) span a direct summand isomorphic to \((\mathbf Z/\ell)^4\). Its image by the Galois symbol with modulus \(\ell^r\) is zero for \(1\le r\le h\) and has dimension four over \(\mathbf F_\ell\) for every \(r>h\).

\noindent\textbullet\enspace The four degree-zero cycles

\dispeq{z_{ij}=([P_i]-[0])\times([Q_j]-[0])}{}

in the Albanese kernel span a direct summand isomorphic to \((\mathbf Z/\ell)^4\) both there and in the full integral Chow group of zero-cycles. They vanish over the cyclic extension of degree \(\ell\) used below. At every \(1\le r\le h\) their \'{e}tale cycle classes with modulus \(\ell^r\) vanish. For every \(r>h\) the cycle classes span a group isomorphic to \((\mathbf Z/\ell)^4\).

The cycle formula in higher dimension need not be biadditive. We prove the integral exponent separately in \S{}5 by Weil transfer. Section 6 describes a compatible splitting of the finite coefficient maps. The local calculation in Appendix A needs no estimate for the full global Somekawa group.

\section*{2. Two specified Frobenius matrices}

Put \(n=\ell^{h+1}\). Choose an odd prime \(p>n^2\) congruent to one modulo \(n\), possible by Dirichlet. Over \(\mathbf F_{p^2}\) take an ordinary elliptic curve \(D\) of trace \(2p-n^2\) with maximal endomorphism ring, and a supersingular elliptic curve \(D'\) of scalar Frobenius \(p\). These exist by \href{https://www.numdam.org/item/ASENS_1969_4_2_4_521_0.pdf\#page=17}{Waterhouse, Theorems 4.1 and 4.2}. The first trace is in the Hasse interval and coprime to \(p\), and the second is the scalar endpoint. For the ordinary Frobenius \(\pi\) the element

\dispeq{H=(\pi-p)/n\quad\text{satisfies}\quad H^2+nH+p=0 .}{}

Thus it acts integrally on the Tate module by maximality. It acts invertibly at \(\ell\). With respect to integral bases the two Frobenius matrices are

\dispeq{U=pI+nH,\qquad V=pI.}{(1)}

In particular both are identity modulo \(n\). This choice gives the same threshold on all four entries.

Choose an imaginary quadratic number field in which \(p\) is inert, by taking a negative nonsquare modulo \(p\) as radicand. Lift both smooth Weierstrass equations there with the indicated reductions. Adjoin the coordinates of all \(n\)-torsion points of both lifts and denote the resulting totally imaginary field by \(k\). The chosen place has a prolongation \(w\) with completion still the unramified quadratic extension of \(\mathbf Q_p\). Indeed (1) and good reduction show that all the indicated torsion was already rational in that completion. Write \(E,E'\) for the lifted curves over \(k\).

Let \(L\) be the cyclic degree-\(\ell\) subfield of \(\mathbf Q(\mu_p)\). It lies in a cyclic extension of degree \(n\) there. At \(p\) both extensions are totally ramified. Put

\dispeq{X=\operatorname{Res}_{k/\mathbf Q} E,\qquad
          X'=\operatorname{Res}_{k/\mathbf Q} E',\qquad
          A=\ker(\operatorname{Res}_{L/\mathbf Q}X_L\to X)}{}

using addition. Use \(X'\) similarly to define \(B\). The kernels are connected, by the split sum descriptions. Take bases of \(E[\ell](k), E'[\ell](k)\) as rational points of \(X,X'\), then repeat each in every coordinate of the respective kernel. This gives precisely the rational \(P_i,Q_j\) of the statement.

\section*{3. Global vanishing and local independence}

At level \(m=\ell^r,\ r\le h\), choose an \(m\)-division \(U_0\) of the original marked point on \(X\) of order dividing \(\ell^{r+1}\), rational by construction. In the split coordinates of \(A\) use

\dispeq{(U_0-\ell U_0,U_0,\ldots,U_0).}{}

The sum is zero, and multiplying by \(m\) gives the diagonal point. Make the same choice for \(B\). These choices give Kummer cocycles on the cyclic group \(C_\ell\) with values in the submodules generated by the coordinate differences and their translates. On those modules the action factors through \(C_\ell\), even though the full torsion of \(X,X'\) need not be rational. All coordinates are differences of rational points on \(X,X'\).

In cyclic degree-two cohomology, inflation along \(C_{\ell^2}\twoheadrightarrow C_\ell\) multiplies representatives by \(\ell\) and changes the norm subgroup \(N\) to \(\ell N\). Annihilation by \(\ell\) in the \emph{old quotient} alone does not prove vanishing after inflation. Instead work in the submodule of the augmentation kernel with coordinates in \(\langle\ell U_0\rangle\), cyclic of order \(m\), and similarly in the other kernel. Each cocycle has value at a generator of \(C_\ell\) equal, up to sign convention, to a difference of adjacent coordinate units times \(\ell U_0\). Its degree-one class is killed by \(\ell\), also before taking the cup. To force inflation of the cup to vanish simply use a cyclic lift of degree \(\ell^{r+1}\), which exists inside \(\mathbf Q(\mu_p)\) because \(n\mid p-1\). Its degree-two inflation is multiplication on representatives by \(\ell^r=m\), now zero in the coefficient module itself. The inflation formula follows by lifting a generator in the extension representing a two-class and taking its \(\ell^{r+1}\)-st instead of its \(\ell\)-th power. This proves global vanishing. Only the lift of the indicated larger degree is used in the proof.

Now extend to \(k_w\) and project to the identity factor of each Weil restriction from \(k\). This is available from the distinguished embedding \(k\to k_w\). The resulting kernel varieties are exactly the two local sum kernels for \(E,E'\) and the common cyclic totally ramified extension. A Frobenius lift fixing that extension exists by total ramification. The augmentation module and its dual are free of rank one over \(O=\mathbf Z_\ell[\zeta_\ell]\), with \(\zeta_\ell\) acting by a chosen inertia generator. The matrices of (1) therefore give the local Frobenius operators of Appendix A, including the second dual via the elliptic principal polarization. In particular

\dispeq{Z\longmapsto VZ-ZU=-nZH}{}

has all four elementary divisors of valuation \((\ell-1)(h+1)\) at \(\zeta_\ell-1\) and disjoint Frobenius spectra. The four projected points in pairs are bases for the point spaces of Appendix A. Indeed the invariant \(\ell\)-torsion in each local augmentation kernel consists of the constant-coordinate tuples of original \(\ell\)-torsion. Thus Theorem B in Appendix A gives the full local quotient of order \(\ell^4\), exponent \(\ell\), detected at every \(r>h\). In particular the four rational symbols have the asserted independence at these levels. They split off integrally by the local quotient modulo \(\ell\) and the exponent-\(\ell\) bound on the four original symbols. Field extension in this argument can be made by restricting the cohomology classes and using the local symbol on the indicated points.

\section*{4. The cycle test}

Write \(a,b\) for the dimensions and \(D=a+b\). Only the mixed part of

\dispeq{H^{2D}(A\times B,\mathbf Z/m(D))}{}

is needed. In each variable subtract the projector that pushes to the other factor and inserts the origin. On the geometric cohomology complex these projectors remove the top degree of the respective variable. Their mixed complement \(K\) has top degree \(u=2D-2\) with coefficient \(M=A[m]\otimes B[m]\), by Poincar\'{e} duality. The maps on derived complexes exist by trace and the section of the structure map, with their twists and shifts. The top edge to \(H^2(\mathbf Q,M)\) can be seen directly. Cup with the two universal multiplication-by-\(m\) torsor classes and push to the ground field. On geometric \(H^u\) this is an isomorphism up to the standard sign, since each universal class is the identity on geometric first homology, and the map to \(M[-u]\) factors through top truncation. By the projection formula its value on \(z_{ij}\) is the corresponding Kummer cup.

In particular the high-level values are independent. For independence of the cycles modulo \(\ell\), apply this test at \(r=h+1\) after localization and projection, taking the push of any zero-cycle by the indicated maps of varieties. On \textbf{every} zero-cycle the answer lies in the local symbol image by the closed-point projection formula. This group is killed by \(\ell\), so even divisibility by \(\ell\) in the full Chow group would contradict independence.

For the converse detection over \(\mathbf Q\) at odd \(\ell\), cohomological dimension two suffices. At \(\ell=2\) there is a real-place issue. Here are details including the exponent assertion for the images of the cycles.

\noindent\textbullet\enspace At the real place \(A[m]\) and \(B[m]\) are induced from the complex place. Indeed the embeddings of \(k\) occur in disjoint conjugate pairs, and the sum kernel commutes with this decomposition. Hence \(M\) and \(H^{u-1}(K)\) are cohomologically trivial at the real place in positive degree: in each K\"{u}nneth term at least one of the top-minus-one factors occurs, and tensor with an induced module is induced.

\noindent\textbullet\enspace For \(K'=\tau_{\le u-1}K\) restriction on \(H^{2D}(-,K')\) to the real place is an isomorphism. For the part through degree \(u-2\), the assertion in degrees \(2D,2D+1\) follows by successive truncations from \href{https://www.jmilne.org/math/Books/ADTnot.pdf\#page=65}{Milne I.4.10(c)}, since the relevant ordinary group cohomology degrees are at least three, including the preceding terms needed for the comparison. On adding \(H^{u-1}\), degree three is again an isomorphism and degree two surjects onto zero by the previous bullet. For clarity, in adjoining a cohomology module in degree \(i\le u-2\) the term immediately preceding degree \(2D\) has degree \(2D-1-i\ge3\) on that module. In the final step \(i=u-1\) only surjectivity of this preceding term is required. Exactness gives the assertion.

\noindent\textbullet\enspace The map \(H^{2D}(\mathbf R,K')\to H^{2D}(\mathbf R,K)\) is injective since \(H^1(\mathbf R,M)=0\). Consequently on the mixed group the top edge and real restriction together detect vanishing. Indeed a class of edge zero comes from \(K'\) and if it restricts to zero its lift restricts to zero as well.

\noindent\textbullet\enspace Here the real cycle classes are zero. Both real point groups are connected, since each paired factor is a complex abelian variety viewed as a real Lie group. Translation by a real point is equivariantly homotopic to the identity along a path of real points. Thus the two point classes agree by finite \'{e}tale comparison over \(\mathbf R\) with complex-conjugation equivariant cohomology (equivalently apply the equivariant comparison over \(\mathbf C\) and derived invariants). This concerns the arithmetic classes including the real terms.

The edge on our four cycles is always killed by \(\ell\), and is zero for \(r\le h\). This proves both assertions on their cohomological images. None of this calculation identifies the full kernel on the ambient Chow group.

\section*{5. Integral order of the boxes}

Write \(d=[r]-[0]\) on an elliptic curve \(E/k\), where \(\ell r=p_0\) and \(\ell p_0=0\). Use \(k/\mathbf Q\) as in \S{}2. We claim that in the integral zero-cycle group modulo rational equivalence on \(X=\operatorname{Res}_{k/\mathbf Q}E\) the difference of the corresponding rational point and the origin belongs to

\dispeq{\ell\operatorname{CH}_0(X)\ \cap\ \operatorname{CH}_0(X)[\ell].}{}

Here \([p_0]=[0]+\ell d\) and \(\ell^2d=0\) in the Chow group of the elliptic curve, by its identification in degree zero with the curve.

We use \href{https://sites.ualberta.ca/~karpenko/publ/weil.pdf\#page=6}{Karpenko, Weil transfer of algebraic cycles, Lemma 2.1, Definition 2.2 and Corollary 3.3}. For smooth quasi-projective varieties over finite separable extensions the operation on integral cycles given by exterior product over embeddings passes to Chow groups. This operation is generally nonlinear. We use no general assertion about its commutation with pullback.

Choose a Galois closure \(\Omega\) and index the factors over it by embeddings of \(k\). Take one representative of each orbit of nonempty subsets \(S\) of these indices. Over the fixed field of the stabilizer of \(S\), the indexing algebra decomposes according to the orbits of that stabilizer. Form \(Y_S\) as the exterior product over those orbits of the Weil transfers of \(d\) on selected orbits and of the origin on the others, with the curves and points base changed to the corresponding fields. Writing \(a=|S|\), transfer of \([0]+\ell d\) minus the origin is

\dispeq{\sum_{[S]}\ell^a\operatorname{cor}Y_S .}{}

Indeed expand the product on cycles before passing to rational equivalence. Each pushforward lists the subsets in its orbit exactly once over the splitting field. Flat extension is injective on cycles here, so this verifies the cycle identity without assuming injectivity on Chow groups. Transfer of the single point \([p_0]\) gives its rational point on \(X\).

Multiplying each selected input by \(c\) multiplies \(Y_S\) by \(c^a\). With \(c=\ell^2\) and \(c=1+\ell^2\), the relation \(\ell^2d=0\) gives the two annihilators

\dispeq{\ell^{2a},\qquad (1+\ell^2)^a-1.}{}

The second has valuation \(2+v_\ell(a)\). Raising to a power prime to \(\ell\) preserves valuation two of the difference from one, and every further \(\ell\)-th power raises the valuation by one by binomial expansion, also at two. Since \(v_\ell(a)\le a-1\), their gcd divides \(\ell^{a+1}\). This proves the claim term by term.

In \S{}2 each marked point comes from such an \(r\), since \(h\ge1\) and the full \(n\)-torsion is available over \(k\). Over \(L\) the proper morphism

\dispeq{X_L\longrightarrow A_L,\qquad t\longmapsto(t,\ldots,t,-(\ell-1)t)}{}

carries \(p_0\) to the repeated tuple. Use the same argument for \(B\). Thus over \(L\) each box is the exterior product of an \(\ell\)-divisible class with an \(\ell\)-killed one, hence zero. Restriction followed by pushforward gives \(\ell z_{ij}=0\). The independence of \S{}4 now supplies an integral retraction by extending the four coordinates on the span modulo \(\ell\) to the full vector space modulo \(\ell\). Restricting that retraction to the Albanese kernel proves the second splitting. The analogous vanishing of the symbols over \(L\) follows by applying the displayed morphisms to division points and using bilinearity. No extension of degree prime to \(\ell\) kills a nonzero marked combination, by transfer.

\section*{6. A summand of the finite coefficient maps}

Put \(Y=A\times B,\ s=h+1,\ R_r=\mathbf Z/\ell^r\). Write \(C\) for either \(\operatorname{CH}_0(Y)\) or \(K(\mathbf Q;A,B)\). For cycles take \(H_r=H^{2D}_{\mathrm{et}}(Y,R_r(D))\), and for symbols take \(H_r=H^2(\mathbf Q,A[\ell^r]\otimes B[\ell^r])\). Write \(H_r=H^i(T_r)\), where \(T_r\) is reduction of the respective lattice \(\mathbf Z_\ell(D)\) or \(T_\ell A\otimes_{\mathbf Z_\ell}T_\ell B\). The maps \(c_r:C/\ell^r\to H_r\) commute with coefficient reduction. For the symbol this uses multiplication by \(\ell\) on each torsion factor in descending one level.

\textbf{Corollary.} The system of these finite maps has a direct summand

\dispeq{\mathbf F_\ell^4\longrightarrow R_{\min(r,s)}^4,\qquad e_a\longmapsto\ell^h e_a.}{}

The source sections use the four marked elements \(z_a\) in the respective group. Target transitions are reductions. The cokernels thus have a compatible summand \(R_{\min(r,h)}^4\). The splitting is one of groups and need not be canonical.

\textbf{Proof.} The inputs are \(\ell z_a=0\), vanishing of \(x_{h,a}=c_h(z_a)\) and a homomorphism \(d:H_s\to M\) with \(\ell^sM=0\), independent \(d(x_{s,a})\) and \(\ell d(\operatorname{im}c_s)=0\). For symbols restrict to \(k_w\) and project as in \S{}3. For cycles first apply the cup and trace of \S{}4. On every closed point the projection formula gives the corestriction of the cup for its two coordinates. On extending scalars the residue algebra is a product of fields, giving a sum of local symbols. The same restriction and corestriction formula applies to every symbol. Thus Appendix A bounds the image of the entire source, which is essential here.

For a fixed \(a\), suppress its index. The short exact sequence of sheaves or Galois modules

\dispeq{0\to T_r\xrightarrow{j_r=\ell^h}T_{r+h}\to T_h\to0}{}

shows that \(x_{r+h}=j_{r*}y_r\) for some \(y_r\in H_r\). Here the injection is multiplication on a single lattice, not the tensor product of two torsion inclusions. Reducing to level \(r\) gives \(\ell^h y_r=x_r\), so \(\ell^s y_r=0\). The \(y_r\) may be chosen compatibly. Indeed the possible choices form a nonempty coset under the connecting image of \(H^{i-1}(T_h)\). Reduction from the sequence for \(r+1\) to that for \(r\) is the identity on \(T_h\). Thus a choice one level higher can be corrected by a connecting image to give any prescribed choice below. This argument does not require surjectivity of \(H_{r+1}\to H_r\).

At level \(s\) the elements \(d(y_{s,a})\) generate a free \(R_s\)-submodule of rank four. A nonzero relation with minimum coefficient valuation \(v<s\) would, after multiplying by \(\ell^{s-1-v}\), contradict independence of \(d(x_{s,a})\). Split this free submodule by extending its coordinate functionals to \(M\). Indeed \(R_s\) identifies with \((\mathbf Q/\mathbf Z)[\ell^s]\), and any homomorphism into the divisible group \(\mathbf Q/\mathbf Z\) extends, automatically landing in this subgroup since \(\ell^s M=0\). Composition with \(d\) yields

\dispeq{f_s:H_s\longrightarrow R_s^4,\qquad
 f_s(y_{s,a})=e_a,\qquad f_s(\operatorname{im}c_s)=\ell^h R_s^4.}{}

The last equality uses both the bound for \textbf{all} cycles or symbols and the four marked classes. Independence on the four alone would not prove the cokernel assertion.

For \(r>s\) compose reduction to \(s\) with \(f_s\). For \(r<s\) proceed downwards. The kernel of \(H_{r+1}\to H_r\) is killed by \(\ell\) by the coefficient sequence with kernel \(T_1\). Consequently reduction of \(f_{r+1}\) modulo \(\ell^r\) factors through the image in \(H_r\), and the extension argument above extends it to \(f_r\) on all of \(H_r\). At every stage \(f_r(y_{r,a})=e_a\). The sections \(e_a\mapsto y_{r,a}\) are well defined and compatible.

Define \(p:C\to\mathbf F_\ell^4\) by identifying \(f_sc_s\) with coordinates in \(\ell^hR_s^4\). It sends the marked elements to the basis and factors through every \(C/\ell^r\). Compatibility gives \(f_rc_r=\ell^h p\) in \(R_{\min(r,s)}^4\) since every source element lifts from \(C\). Together with the marked sections on the source and the \(y_{r,a}\) on the target this proves the splitting of maps.

\section*{7. Scope and comparisons}

The varieties may change with the prime and the delay. We restrict the splitting statement to finite coefficients. Simultaneous thresholds on one fixed pair are not asserted. \href{https://arxiv.org/abs/2612.13266v2}{Hiranouchi, v2} studies failure of finite detection at the residue prime, including a change between levels 5 and 25. Our local calculation uses a different residue prime from the coefficient prime. For related questions see \href{https://www.numdam.org/item/ASENS_2016__49_2_483_0/}{Esnault and Wittenberg} and, for tori, \href{https://arxiv.org/abs/0706.4354}{Spie\ss{} and Yamazaki}.

\section*{Appendix A. Local symbols in characteristic zero}

Let \(F\) be a nonarchimedean local field of characteristic zero of residue characteristic \(p\), \(A,B\) abelian varieties over \(F\), and \(\ell\ne p\) prime. Write \(G=K(F;A,B)\), with finite point transfers, projection formula and Weil reciprocity. Write

\dispeq{s_j:G/\ell^j\longrightarrow H^2(F,A[\ell^j]\otimes B[\ell^j])}{}

for the Galois symbol given by the corestriction of the cup of the two Kummer classes. The index \(j\ge1\) denotes the \textbf{exponent} in \(\ell^j\). For the definitions in characteristic zero see \href{https://arxiv.org/pdf/1703.06974\#page=7}{Gazaki, \S{}2.2}.

\section*{A.1. An elementary-divisor formula}

Assume \(F\) contains \(\mu_\ell\). Suppose inertia on

\dispeq{M=T_\ell A,\qquad N=T_\ell B^\vee}{}

acts through a common tame cyclic quotient of order \(\ell\), and on each module the quotient has no nonzero invariants. Use a generator \(\tau\) and

\dispeq{R=\mathbf Z_\ell[\zeta_\ell],\quad \lambda=\zeta_\ell-1,\quad
                     e=\ell-1=v_\lambda(\ell).}{}

For \(\ell=2\), these give \(R=\mathbf Z_2,\ \lambda=-2\). Regard both modules as free \(R\)-modules by \(\zeta_\ell\mapsto\tau\), which is possible by the cyclotomic polynomial and torsion-freeness. Say their ranks are \(a,b\). A lift of arithmetic Frobenius acts by \(R\)-linear \(U,V\), since the residue cardinality is \(1\bmod\ell\). Assume

\dispeq{U,V\equiv 1\bmod\lambda .}{}

This is independent of the lift. Form the map on the free module of \(b\times a\) matrices

\dispeq{D(H)=VH-HU .}{}

Let \(d_1,\ldots,d_{ab}\) be the valuations of its elementary divisors over \(R\), with \(+\infty\) for a zero entry on a Smith diagonal.

\textbf{Theorem B.} The group \(G/\ell^j\) is generated for all \(j\) by the same \(ab\) symbols of rational \(\ell\)-torsion points. One has

\dispeq{\dim_{\mathbf F_\ell}\operatorname{im}(s_j)
                             =\#\{i:d_i\le ej\}.}{(A.1)}

If \(U,V\) have disjoint spectra over an algebraic closure of \(\operatorname{Frac}(R)\), then

\dispeq{G/\ell^j\simeq(\mathbf Z/\ell)^{ab},\qquad
      \dim_{\mathbf F_\ell}\ker s_j=\#\{i:d_i>ej\}}{(A.2)}

at \textbf{every} level. The generating symbols span a subgroup of \(G\) mapping isomorphically to all the quotients. In particular it is a direct summand. Formula (A.1) by itself does not assert that any undetected directions when \(D\) is singular survive in the Somekawa group.

\section*{A.2. Symbols over all finite extensions}

For an abelian variety \(J\) over a local field and each finite extension \(L\), \(J(L)\) is compact with an open pro-\(p\) subgroup on which \(\ell\) is invertible. For instance the formal group on a sufficiently small open gives such a subgroup. Reduction to the finite quotient and lifting torsion using divisibility of this subgroup give

\dispeq{J(L)/\ell^j=J(L)[\ell^\infty]/\ell^j .}{}

For \(A\), inertia invariants on the torsion are exactly \(\lambda^{-1}M/M\), all rational by the assumption on \(U\). The analogous statement holds for \(B^\vee\). For \(T_\ell B\) the Weil pairing gives the \(\mathbf Z_\ell\)-dual of \(N\) with twist one. Inertia on the twist is trivial, so the dual uses the inverse action. In particular the inertia quotient is the same, its \(R\)-rank is \(b\) and its Frobenius reduces to the identity modulo \(\lambda\). To see the last assertion, the action before the twist on an \(R\)-linear dual written with the conjugate scalar structure is the conjugate inverse transpose. Passing from the \(R\)-dual to the \(\mathbf Z_\ell\)-dual tensors with the inverse different, a free rank-one fractional ideal with no additional action of the chosen Frobenius. The twist scalar is \(1\bmod\ell\).

If inertia over \(L\) still maps onto the quotient, the two point groups modulo \(\ell^j\) are generated by the indicated ground-field points, of ranks \(a,b\) over \(\mathbf F_\ell\). Any symbol from \(L\) is therefore a sum of ground-field symbols multiplied by \([L:F]\) modulo \(\ell^j\), by the projection formula.

If inertia over \(L\) is trivial on these modules, a symbol over \(L\) vanishes modulo \(\ell^j\) by the following projection formula argument. Any \(\ell\)-primary torsion point of \(B(L)\) becomes \(\ell^j\)-divisible over a finite unramified extension \(L'/L\), since inertia acts trivially on all those torsion points. Every \(\ell\)-primary torsion point of \(A(L)\) is a norm from \(L'\). Indeed the Frobenius sum of length \([L':L]\) on the rational Tate space is invertible, since neither Frobenius nor the indicated power has eigenvalue one, by finiteness of rational \(\ell\)-primary torsion over a local field. Thus this sum is onto on the rational Tate space modulo the lattice. A preimage is fixed by the indicated Frobenius power, by multiplying the equation by Frobenius minus one. Lift the first entry by norm and restrict the second. This proves vanishing. The alternatives exhaust all extensions. We have proved the generator bound using just bilinearity and the projection formula.

\section*{A.3. Computing the symbol image}

Put \(m=\ell^j\). Local Tate duality tests \(H^2(F,A[m]\otimes B[m])\) by

\dispeq{\operatorname{Hom}_{G_F}(A[m],B^\vee[m]).}{(A.3)}

The value on the symbol of \(P,Q\) is the cup of the image of the Kummer class of \(P\) under this homomorphism with the Kummer class of \(Q\), followed by the Weil pairing and the local invariant. Recall that Kummer images for \(B^\vee,B\) are orthogonal here. This also follows without the equality of annihilators: on \(B^\vee\times B\) the Weil cup of the two universal division torsors is, up to sign, the Chern class modulo \(m\) of the rigidified Poincar\'{e} bundle. The equality on geometric cohomology is the definition of the duality pairing. To pass to arithmetic cohomology, apply the projectors subtracting restriction along zero in each variable. They kill all geometric degrees below two on the product by K\"{u}nneth. Hochschild--Serre therefore detects equality in degree two on that component. Evaluation at a field point gives zero since the line there is trivial.

We spell out the rest of the duality calculation to track the possible loss of one \(\lambda\). Write \(P_x=x/\lambda\bmod M\), \(x\in M\), and identify \(A[m]\) with \(M/mM\) by dividing by \(m\). Its Kummer class is represented by

\dispeq{g\mapsto(gx-x)/\lambda .}{}

Any member of (A.3) is represented by an \(R\)-linear lift \(H:M\to N\) satisfying \(D(H)\in m\operatorname{Hom}_R(M,N)\). Commuting with \(\tau\) gives \(R\)-linearity modulo \(m\), and then freeness supplies the lift. Conversely the conditions on inertia and Frobenius suffice. Compare the transported Kummer class with the Kummer class of \(Hx/\lambda\bmod N\). On inertia their cocycles agree. On the chosen Frobenius the difference is

\dispeq{-D(H)x/\lambda\bmod mN .}{(A.4)}

It is an unramified cocycle valued in \((N/mN)^I=(m/\lambda)N/mN\). Frobenius acts trivially on this last group. Thus after identifying this unramified \(H^1\) with \(N/\lambda N\) its coordinate is

\dispeq{- (D(H)/m)x\bmod\lambda .}{}

The answer is independent of the lift since \(D\) is zero modulo \(\lambda\). In particular division was performed on the integral lifts, before reducing.

The unramified classes just used pair perfectly with \(B(F)/m\) by the Weil cup with Kummer. Here is a direct verification. For \(L_B=T_\ell B\) with the inertia \(R\)-structure, the Kummer class of \(y/\lambda\bmod L_B\) restricts on a tame inertia generator to \(y\bmod (\lambda,m)L_B\). These span

\dispeq{H^1(I,B[m])=L_B/\lambda L_B .}{}

Indeed the prime-to-\(\ell\) part contributes no cohomology and a generator evaluates the cocycle modulo its difference operator. This group pairs perfectly with \((N/mN)^I\) by finite duality of invariants and coinvariants. The residue of the cup of an unramified class with such a Kummer class is the pairing of its Frobenius value with this inertia value, up to the common orientation unit. This follows from the product on the Hochschild--Serre sequence for inertia: the two factors use bidegrees \(1,0\) and \(0,1\), and \(H^2(F,\mu_m)=H^1(k_F,H^1(I,\mu_m))\), where \(k_F\) denotes the residue field. Both factors are Frobenius invariant with the tame twist, since they are killed by \(\ell\) and \(\mu_\ell\subset F\). In particular the residue detects the whole pairing.

Consequently the dual image on the tensor of the two generating point spaces is, under these perfect identifications, the subspace of matrices

\dispeq{\left\{(D(H)/m)\bmod\lambda:\ H\in\operatorname{Hom}_R(M,N),
                                             \ D(H)\in m\operatorname{Hom}_R(M,N)\right\}.}{}

In Smith bases a direction is present precisely when its valuation is at most \(ej\). This proves (A.1). Disjoint spectra make \(D\) invertible rationally, so at large \(j\) we have the whole space. No nontrivial relation between the specified order-\(\ell\) generators can hold modulo \(\ell\): such a relation would express their combination as \(\ell z\), and at every larger level \(\ell z\) is zero by \S{}A.2. This contradicts detection at a large level. Thus the same generators are independent at every level. They give a section of reduction on their span, proving (A.2).

\section*{Contributions and AI use}
\begingroup\hyphenpenalty=10000\exhyphenpenalty=10000\emergencystretch=1.5em
\noindent Dr Raj Kadiwar initiated and directed the research programme, established its objectives and commissioned independent critical assessments of the mathematical arguments.\par
\smallskip\noindent An investigation with Google Gemini suggested opposite cubic twists and a possible toric test for a mixed zero-cycle. That question motivated this work. The proofs do not assume the proposed test.\par
\smallskip\noindent OpenAI Codex developed the constructions and proofs, drafted the paper and checked the arguments. It developed the proof of the splitting at finite coefficient levels in Section 6. Recent proof checks in the programme used Codex GPT-6.3 Astra.\par
\smallskip\noindent The author has reviewed the manuscript but has not personally verified every technical proof. Independent specialist verification and full formal verification remain outstanding.
\par\endgroup
\begingroup
\small
\raggedright

\endgroup
\par\addvspace{1.4\baselineskip}
\noindent\begin{minipage}{\linewidth}
\footnotesize\raggedright
\textsc{Dr Raj Kadiwar}\enspace\textperiodcentered\enspace Independent Researcher, London, United Kingdom\par
\href{mailto:\CorrespondenceEmail}{\CorrespondenceEmail}\enspace\textperiodcentered\enspace
\href{\ResearcherORCID}{ORCID 0009-0004-8999-0262}\par
\smallskip
This preprint and its \LaTeX{} source are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
Third-party material is excluded.\par
\end{minipage}
\end{document}